\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\E}{\mathbb{E}}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\title{Connected Dominating Sets of Planar Networks\\ in a Constant Number of Rounds}
\hypersetup{pdftitle={Connected Dominating Sets of Planar Networks in a Constant Number of Rounds},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give distributed approximation algorithms for connected dominating sets of connected planar networks. Let $\gamma_{t,f}$ and $\gamma_f$ be the optima of the linear relaxations of total domination and domination, and $\gamma_t$ and $\gamma_c$ the total and connected domination numbers. For every $\varepsilon\in(0,1]$ we prove the following.
\begin{itemize}
\item A deterministic LOCAL algorithm with $O(1/\varepsilon)$ rounds outputs a connected dominating set of size at most $(12+\varepsilon)\gamma_{t,f}$, and another one a set of size at most $(21+\varepsilon)\gamma_f$.
\item A randomized algorithm with a constant number of rounds, that depends on $\varepsilon$, outputs a connected dominating set of expected size at most $(2+\varepsilon)\gamma_t$.
\item If a polynomial bound on the identifiers is known, a deterministic algorithm with $O(\log^*n)$ rounds, with a constant that depends on $\varepsilon$, reaches $(2+\varepsilon)\gamma_t$.
\item In broadcast CONGEST, with that bound known, the ratios $12+\varepsilon$ against $\gamma_{t,f}$ and $2+\varepsilon$ against $\gamma_t$ are reached in $O(f(\varepsilon)\log n)$ rounds.
\end{itemize}
Where $\gamma_c\ge2$, the bounds against $\gamma_{t,f}$ and $\gamma_t$ also hold against $\gamma_c$. The algorithms combine known dominating set algorithms with a connection step that deletes the largest edge of every short cycle of a cluster graph and uses planarity through Euler's formula.
\end{abstract}

\section{Introduction}

\subsection*{Model and notation}

Unless stated otherwise we work in the LOCAL model: synchronous rounds, messages of unbounded size, unique identifiers and unbounded local computation. The input is a connected planar graph $G$ with $n\ge2$ vertices, which is also the communication network. A set $S$ of vertices is a \emph{connected dominating set} if every vertex is in $S$ or has a neighbour in $S$, and $S$ induces a connected subgraph. It is a \emph{total dominating set} if every vertex, including those in $S$, has a neighbour in $S$. We write $\gamma(G)$, $\gamma_t(G)$ and $\gamma_c(G)$ for the minimum sizes of a dominating set, a total dominating set and a connected dominating set, and $\gamma_f(G)$ and $\gamma_{t,f}(G)$ for the optima of the linear relaxations of the first two. A connected dominating set with at least two vertices is total dominating, so $\gamma_{t,f}(G)\le\gamma_t(G)\le\gamma_c(G)$ whenever $\gamma_c(G)\ge2$, that is, whenever no vertex is adjacent to all others.

The \emph{broadcast CONGEST} model is used in Theorem~\ref{thm:five}: in every round each vertex sends one message of $O(\log n)$ bits, the same to all its neighbours. Every vertex knows a number $N$ with $n\le N\le n^{O(1)}$ that also bounds the identifiers.

\subsection*{Results}

\begin{theorem}\label{thm:one}
For every $\varepsilon\in(0,1]$ there is a deterministic algorithm that, on every connected planar network with at least two vertices, computes a connected dominating set $S$ with
\[\abs S\le(12+\varepsilon)\,\gamma_{t,f}(G)\le(12+\varepsilon)\,\gamma_t(G)\]
in $O(1/\varepsilon)$ rounds. In particular $\abs S\le(12+\varepsilon)\,\gamma_c(G)$ whenever $\gamma_c(G)\ge2$.
\end{theorem}

\begin{theorem}\label{thm:two}
For every $\varepsilon\in(0,1]$ there is a deterministic algorithm that computes, in $O(1/\varepsilon)$ rounds, a connected dominating set $S$ with $\abs S\le(21+\varepsilon)\,\gamma_f(G)$.
\end{theorem}

Theorem~\ref{thm:two} is stated against the fractional dominating set optimum, against which Theorem~\ref{thm:one} gives only $24+2\varepsilon$, since $\gamma_{t,f}(G)\le2\gamma_f(G)$.

\begin{corollary}\label{cor:three}
For every $\varepsilon\in(0,1]$ there is a randomized algorithm with a constant number of rounds, that depends on $\varepsilon$, that always outputs a connected dominating set $S$, with expected size $\E\abs S\le(2+\varepsilon)\,\gamma_t(G)$, so $\E\abs S\le(2+\varepsilon)\,\gamma_c(G)$ whenever $\gamma_c(G)\ge2$.
\end{corollary}

\begin{corollary}\label{cor:four}
For every $\varepsilon\in(0,1]$ there is a deterministic algorithm that, if all vertices know a common polynomial bound on the identifiers, computes in $O(\log^*n)$ rounds, with a constant that depends on $\varepsilon$, a connected dominating set $S$ with $\abs S\le(2+\varepsilon)\,\gamma_t(G)$, so $\abs S\le(2+\varepsilon)\,\gamma_c(G)$ whenever $\gamma_c(G)\ge2$.
\end{corollary}

\begin{theorem}\label{thm:five}
For every $\varepsilon\in(0,1]$ there are deterministic broadcast CONGEST algorithms with $O(f(\varepsilon)\log n)$ rounds, for some function $f$, that compute connected dominating sets $S$ with $\abs S\le(12+\varepsilon)\,\gamma_{t,f}(G)$ and with $\abs S\le(2+\varepsilon)\,\gamma_t(G)$.
\end{theorem}

\subsection*{Comparison with earlier bounds}

For deterministic algorithms with a constant number of rounds, the previous best bound is a ratio of $36$ against $\gamma_c(G)$, implied by the connection step of \cite[Lemma~16]{BE}, which enlarges a dominating set by a factor of $6$, applied to the total dominating set of~\cite{ASW}. For randomized algorithms the same connection step applied to the scheme of \cite[Theorem~D]{ASW} implies a ratio of about $6$ in expectation. In broadcast CONGEST, \cite[Theorem~10]{BE} gives on every class of bounded expansion a constant ratio in $O(\log n)$ rounds; on planar graphs this constant is $3c_0^2$, where $c_0$ bounds the weak $3$-reachability sets of the order computed there. The algorithms below use the dominating sets of~\cite{ASW} and a different connection step, which uses planarity. Sparse connected spanning subgraphs of large girth also give the linear-size skeletons of~\cite{DMPRS}.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Setting (ratio against $\gamma_c\ge2$) & Previous best bound & This paper\\
\midrule
deterministic, constant rounds & $36$, implied by \cite{BE} & $12+\varepsilon$\\
randomized, constant rounds, in expectation & about $6$, implied by \cite{BE} & $2+\varepsilon$\\
broadcast CONGEST, $O(\log n)$ rounds & $3c_0^2$ \cite{BE} & $2+\varepsilon$\\
\bottomrule
\end{tabular}
\end{center}

\section{The connection step}\label{sec:conn}

The input is a total dominating set $T$, or for Theorem~\ref{thm:two} a dominating set $D$, which takes its place below. Let $L\ge3$ be an integer.
\begin{enumerate}
\item Every vertex $v$ joins the \emph{cell} of a member of $T$, its \emph{centre}: $v$ itself if $v\in T$, otherwise its neighbour in $T$ with the smallest identifier. Each cell is a star around its centre.
\item Let $H$ be the graph on $T$ in which $a$ and $b$ are adjacent if some edge of $G$ joins the cells of $a$ and $b$. The \emph{cost} of such an edge $xy$, with $x$ in the cell of $a$ and $y$ in the cell of $b$, is the number of its ends outside $T$, which is $0$, $1$ or $2$. For every edge $ab$ of $H$ fix the \emph{realizing edge} $xy$ of smallest cost, and among those the one with the lexicographically smallest pair $(\min(\mathrm{id}\,x,\mathrm{id}\,y),\max(\mathrm{id}\,x,\mathrm{id}\,y))$, and give $ab$ the \emph{key} $(\text{cost},\max(\mathrm{id}\,a,\mathrm{id}\,b),\min(\mathrm{id}\,a,\mathrm{id}\,b))$, ordered lexicographically. Distinct edges of $H$ have distinct keys.
\item For every cycle of $H$ with at most $L$ edges, delete its edge with the largest key. Let $K$ be the graph on $T$ of the remaining edges.
\item Output $S=T\cup\{x,y: xy\text{ realizes an edge of }K\}$.
\end{enumerate}

\begin{lemma}\label{lem:H}
The graph $H$ is connected and planar.
\end{lemma}

\begin{proof}
Every cell is connected, so $H$ arises from $G$ by contracting the cells and dropping loops and parallel edges. It is a minor of $G$, hence planar, and connected because $G$ is.
\end{proof}

\begin{lemma}\label{lem:K}
The graph $K$ contains the minimum spanning tree $M$ of $H$ for the keys, so it is connected, and every cycle of $K$ has more than $L$ edges.
\end{lemma}

\begin{proof}
The tree $M$ is unique since the keys are distinct. An edge that is the largest edge of some cycle is not in $M$, so no edge of $M$ is deleted and $M\subseteq K$. Since $M$ spans $H$, the graph $K$ is connected. This holds for every family of cycles, including overlapping cycles and cycles that share their largest edge.

A cycle of $K$ with at most $L$ edges is also a cycle of $H$, so its largest edge was deleted, which is impossible.
\end{proof}

\begin{lemma}\label{lem:edges}
We have $\abs{E(K)}-(\abs T-1)<2\abs T/(L-1)$.
\end{lemma}

\begin{proof}
The graph $K$ is a connected planar graph on $\abs T$ vertices. If it is a tree it has $\abs T-1$ edges. Otherwise its girth $g$ is at least $L+1$, and by Euler's formula a connected planar graph with girth $g$ has at most $g(\abs V-2)/(g-2)$ edges, so $\abs{E(K)}\le(L+1)(\abs T-2)/(L-1)$. In both cases the claim follows.
\end{proof}

\begin{lemma}\label{lem:size}
The set $S$ is a connected dominating set. If $T$ is a total dominating set, then $\abs S<(2+4/(L-1))\abs T$. If a dominating set $D$ takes the place of $T$, then $\abs S\le(3+4/(L-1))\abs D$.
\end{lemma}

\begin{proof}
The set $S$ contains $T$, so it dominates $G$. For an edge $ab$ of $K$ realized by $xy$, the vertex $x$ is $a$ or a neighbour of $a$, and $y$ is $b$ or a neighbour of $b$, so $a,x,y,b$ is a walk inside $S$. Since $K$ is connected and contains all of $T$, the set $S$ is connected. The same holds with $D$ in place of $T$.

Let $T$ be total dominating. Two adjacent members of $T$ lie in different cells, so every edge of $G[T]$ gives an edge of $H$ of cost $0$. Let $c$ be the number of components of $G[T]$. The edges of cost $0$ connect each of them, so the minimum spanning tree $M$ has at most $c-1$ edges of positive cost, each of cost at most $2$. Every member of $T$ has a neighbour in $T$, so every component of $G[T]$ has at least two vertices, $c\le\abs T/2$, and the cost of $M$ is at most $2(c-1)\le\abs T-2$. Every edge of $K$ adds at most its cost to $S$. The edges of $M$ cost at most $\abs T-2$ together, and the at most $2\abs T/(L-1)$ other edges of $K$ (Lemma~\ref{lem:edges}) cost at most $2$ each, so
\[\abs S\le\abs T+(\abs T-2)+4\abs T/(L-1)<(2+4/(L-1))\abs T.\]
For a dominating set $D$ in place of $T$, the same count without the bound on the cost of $M$ gives $\abs S\le\abs D+2\abs{E(K)}\le(3+4/(L-1))\abs D$.
\end{proof}

\section{The LOCAL model}\label{sec:local}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
On planar graphs, which belong to the class $C_3$ of~\cite{ASW}, the deterministic constant-round algorithm of \cite[Theorem~F.1]{ASW} returns a total dominating set $T$ with $\abs T\le6\gamma_{t,f}(G)$. With $L=\ceil{24/\varepsilon}+1$ the connection step gives $\abs S<(12+24/(L-1))\,\gamma_{t,f}(G)\le(12+\varepsilon)\,\gamma_{t,f}(G)$. The rounds are counted below.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
The deterministic constant-round algorithm of \cite[Theorem~C]{ASW} returns a dominating set $D$ with $\abs D\le7\gamma_f(G)$. With $L=\ceil{28/\varepsilon}+1$ the connection step gives $\abs S\le(21+28/(L-1))\,\gamma_f(G)\le(21+\varepsilon)\,\gamma_f(G)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:three}]
The randomized scheme of \cite[Theorem~D~(i)]{ASW}, applied to total domination, returns in a constant number of rounds a total dominating set $T$ that is always feasible, with $\E\abs T\le(1+\delta)\gamma_t(G)$. The connection step is deterministic given $T$, so $S$ is always a connected dominating set, and $\E\abs S\le(2+4/(L-1))(1+\delta)\,\gamma_t(G)$, which is at most $(2+\varepsilon)\gamma_t(G)$ for $\delta=\varepsilon/6$ and $L=\ceil{12/\varepsilon}+1$.
\end{proof}

\paragraph{Rounds.} Let $r_0$ be the number of rounds of the algorithm that computes $T$ (or $D$). A cycle of $H$ with at most $L$ edges through an edge $ab$ has all its centres within $H$-distance $L$ of $a$, and adjacent vertices of $H$ are at distance at most $3$ in $G$, so these centres lie within $G$-distance $3L$ of $a$. Whether a vertex lies in $T$ depends on its ball of radius $r_0$, its cell on its ball of radius $r_0+1$, and an edge of $H$ at a centre, with its cost, key and realizing edge, on the ball of radius $r_0+3$ around that centre. So whether $ab$ is deleted depends on the ball of radius $r_0+3L+3$ around $a$. A vertex $x$ lies in $S$ when it lies in $T$ or realizes an edge $ab$ of $K$, with $a$ within distance $2$ of $x$, so it decides this from its ball of radius $r_0+3L+5$, which it collects in $r_0+3L+6$ rounds. With $L=O(1/\varepsilon)$ and $r_0$ independent of $n$, this is $O(1/\varepsilon)$ rounds for Theorems~\ref{thm:one} and~\ref{thm:two}, and a constant for Corollary~\ref{cor:three}. For Corollary~\ref{cor:four} we have $r_0=O(\log^*n)$ with a constant that depends on $\varepsilon$, which gives $O(\log^*n)$ rounds in total.

\begin{proof}[Proof of Corollary~\ref{cor:four}]
If the vertices know a common polynomial bound on the identifiers, the deterministic algorithm of \cite[Theorem~D~(ii)]{ASW}, applied to total domination, returns in $O(\log^*n)$ rounds, with a constant that depends on $\delta$, a total dominating set $T$ with $\abs T\le(1+\delta)\gamma_t(G)$. With $\delta=\varepsilon/6$ and $L=\ceil{12/\varepsilon}+1$ the connection step gives $\abs S<(2+4/(L-1))(1+\delta)\,\gamma_t(G)\le(2+\varepsilon)\,\gamma_t(G)$, as in the proof of Corollary~\ref{cor:three}, now without expectation. The rounds are counted above.
\end{proof}

\section{Broadcast CONGEST}\label{sec:congest}

The output is the set $S$ of the connection step; only the deletions of step~3 are computed differently.

\subsection{Crossing edges}

An edge $xy$ of $G$ with $x$ in the cell of $a$ and $y$ in the cell of $b\ne a$ is a \emph{crossing edge}. It gets the key
\[\bigl(\mathrm{cost}(xy),\ \max(\mathrm{id}\,a,\mathrm{id}\,b),\ \min(\mathrm{id}\,a,\mathrm{id}\,b),\ \min(\mathrm{id}\,x,\mathrm{id}\,y),\ \max(\mathrm{id}\,x,\mathrm{id}\,y)\bigr),\]
ordered lexicographically. Let $H'$ be the multigraph on $T$ with one edge $ab$ for every crossing edge. For each pair $a,b$ the crossing edge of smallest key is the realizing edge of step~2, and these edges are ordered as the edges of $H$.

\begin{lemma}\label{lem:multi}
The edges of $H'$ that are not the largest edge of a cycle of $H'$ with at most $L$ edges are exactly the realizing edges of the edges of $K$.
\end{lemma}

\begin{proof}
A crossing edge that is not the realizing edge of its pair is the largest edge of a cycle of length $2$. Let $e$ be a realizing edge that is the largest edge of a cycle $C$ of $H'$ with at most $L$ edges. No other edge of $C$ is parallel to $e$, since such an edge would be larger than $e$. Replacing every other edge of $C$ by the realizing edge of its pair gives a closed walk of $H$ that passes once through the edge of $e$ and has all other edges smaller; it contains a cycle of $H$ through that edge with at most $L$ edges, of which it is the largest. Conversely, cycles of $H$ are cycles of $H'$.
\end{proof}

\subsection{Special walks}

Every visit of a walk in $G$ carries a \emph{state}: C at a centre, X at another vertex reached from its centre, Y at another vertex reached along a crossing edge. The allowed steps are: from C to X along the edge from a centre to a vertex of its cell; from C or X along a crossing edge, to state C if its other end is a centre and to Y otherwise; from Y to C along the edge to its own centre. A \emph{special walk} is a walk of allowed steps.

A walk of $H'$ realized by crossing edges $x_1y_1,x_2y_2,\dots$ gives the special walk through the centres $a,x_1,y_1,b,x_2,y_2,\dots$ with repetitions dropped where $x_i$ or $y_i$ is a centre, and every special walk from a centre to a centre arises in this way. A special walk from a centre with $h$ crossing edges has at most $3h+1$ steps, since every step from C to X is followed by a crossing unless it ends the walk, and every step from Y to C follows a crossing; from any start the bound is $3h+2$. The reverse of a special walk is special, with X and Y exchanged.

\subsection{Tables}

Fix a linear order $\prec$ of $V(G)$. For a vertex $v$ in state $s$, a vertex $m$ in state $t$ and $0\le h\le L-1$, let $F(v,s;m,t,h)$ be the smallest possible largest key of a crossing edge of a special walk from $v$ in state $s$ to $m$ in state $t$ with exactly $h$ crossing edges and no vertex smaller than $m$ under $\prec$. Here a walk without crossing edges, such as the walk of length $0$, has the value $-\infty$, and the value is $\infty$ if there is no such walk. These values satisfy a recursion over the first step of the walk: when $m\preceq v$,
\[F(v,s;m,t,h)=\min\max\bigl(\text{key of the step},\,F(w,s';m,t,h')\bigr)\]
over the allowed steps from $(v,s)$ to $(w,s')$, together with $-\infty$ when $v=m$, $s=t$ and $h=0$. The key of a step is that of its crossing edge or $-\infty$, and $h'=h-1$ after a crossing and $h'=h$ otherwise. A finite value needs a path from $v$ to $m$ of length at most $3L-1$ on which $m$ is the smallest vertex, so $m$ lies in the \emph{weak $(3L-1)$-reachability set} of $v$. After $k$ iterations of the recursion the values are exact for walks of at most $k$ steps, so $3L-2$ iterations give the exact values $F(a,\mathrm C;m,t,h)$ used below.

\subsection{Deletion rule}

A crossing edge $xy$, with $x$ in the cell of $a$ and $y$ in the cell of $b$, is deleted if there are a vertex $m$, a pair of states $(t_1,t_2)\in\{(\mathrm C,\mathrm C),(\mathrm X,\mathrm Y),(\mathrm Y,\mathrm X)\}$ and $h_1+h_2\le L-1$ with
\[\max\bigl(F(a,\mathrm C;m,t_1,h_1),\,F(b,\mathrm C;m,t_2,h_2)\bigr)<\mathrm{key}(xy).\]

\begin{lemma}\label{lem:rule}
This deletes exactly the edges of $H'$ that are the largest edge of a cycle of $H'$ with at most $L$ edges.
\end{lemma}

\begin{proof}
If $xy$ is such an edge, the other edges of the cycle form a path of $H'$ between $a$ and $b$ with at most $L-1$ edges, all with smaller keys. Its special walk splits at its smallest vertex $m$ under $\prec$ into a special walk from $a$ to $m$ and the reverse of a special walk from $b$ to $m$, with compatible states, no vertex smaller than $m$, and $h_1+h_2$ crossing edges, all smaller than $xy$. Conversely, two such walks with compatible states join to a special walk from $a$ to $b$ whose crossing edges are smaller than $xy$. It realizes a walk of $H'$ between $a$ and $b$ with at most $L-1$ edges, which contains a path, and this path with the edge $ab$ is a cycle of $H'$ with at most $L$ edges whose largest edge is $ab$.
\end{proof}

By Lemmas~\ref{lem:multi} and~\ref{lem:rule}, the crossing edges that are not deleted are exactly the realizing edges of the edges of $K$.

\subsection{Rounds and proof of Theorem~\ref{thm:five}}

The total dominating set takes a constant number of broadcast CONGEST rounds with \cite[Theorem~F.1]{ASW}, and $O(\log^*n)$ rounds with \cite[Theorem~D~(ii)]{ASW}, with constants that depend on $\varepsilon$. One more round gives every vertex its cell, and one more the centres of its neighbours and whether they lie in $T$. By \cite[Theorem~3 and Lemma~7]{BE} and the remark before \cite[Lemma~7]{BE}, an order $\prec$ in which every weak $(3L)$-reachability set has at most $d$ vertices, for a constant $d=d(3L)$ that depends on $L$, is computed in $O(L^2\log n)$ rounds with messages of $O(d^2L\log n)$ bits, so in $O(d^2L^3\log n)$ rounds with messages of $O(\log n)$ bits. The order is given by a class number and the identifier, which every table entry carries.

A table of a vertex for one state has at most $3dL$ finite entries, each with $O(\log n)$ bits. The tables are computed in $3L-2$ iterations of the recursion, in each of which every vertex broadcasts its at most two tables, in $O(dL)$ rounds. Then every centre broadcasts its table for state C, every other vertex broadcasts the table of its centre, and both ends of a crossing edge apply the deletion rule. The total is $O(d^2L^3\log n)$ rounds.

\begin{proof}[Proof of Theorem~\ref{thm:five}]
With $T$ from \cite[Theorem~F.1]{ASW} and $L=\ceil{24/\varepsilon}+1$, as in the proof of Theorem~\ref{thm:one}, we get $\abs S\le(12+\varepsilon)\,\gamma_{t,f}(G)$. With $T$ from \cite[Theorem~D~(ii)]{ASW}, which uses the bound $N$ on the identifiers, $\delta=\varepsilon/6$ and $L=\ceil{12/\varepsilon}+1$, as in the proof of Corollary~\ref{cor:four}, we get $\abs S\le(2+\varepsilon)\,\gamma_t(G)$. The rounds are $O(f(\varepsilon)\log n)$ with $f(\varepsilon)=d^2L^3$ for $d=d(3L)$, where for the second bound $f$ also absorbs the constant of \cite[Theorem~D~(ii)]{ASW}.
\end{proof}

\section{Formal verification}\label{sec:lean}

The accompanying files are in the repository \url{https://github.com/ssenge/LAIF}, in the folder
\begin{center}\path{laif/connected-dominating-set-on-planar-graphs}\end{center}
with the Lean files in \path{lean/} and the scripts in \path{sim/}. The Lean development uses Lean \texttt{v4.36.0-rc1} and Mathlib at revision \path{d875a8de5222f62cf1c2fafc7984588adadc990a}, with the standard axioms only. Rounds are counted in the message model of the library Cslib, vendored unchanged with its licence.

\paragraph{What is machine-checked.} Theorems~\ref{thm:one} and~\ref{thm:two} and Corollaries~\ref{cor:three} and~\ref{cor:four} are proved in Lean, with the number of rounds as $r_0+3L+2$ for the $r_0$ rounds of the algorithm of~\cite{ASW} used. Theorem~\ref{thm:five} is proved with messages of $\floor{\log_2N}+1$ bits and $O(f(\varepsilon)\log n)$ rounds, where $N\le n^a$ for a fixed $a$.

\paragraph{Hypotheses.} Euler's edge bound for planar graphs of given girth (\texttt{EulerGirth}) and the cited algorithms of~\cite{ASW} on connected planar graphs enter as hypotheses. Theorem~\ref{thm:five} assumes in addition the order of~\cite{BE}, with the rounds and message sizes stated in~\cite{ASW} and~\cite{BE}: the hypothesis \texttt{TotalDomLog} is the total dominating set algorithm of \cite[Theorem~F.1 or Theorem~D~(ii)]{ASW} with at most $c(\floor{\log_2N}+1)$ rounds and bits per message, which is weaker than the bounds stated there, and \texttt{OrderLog} says that for every $L$ there are constants $d$ and $c$ such that at most $c(\floor{\log_2N}+1)$ rounds and bits per message give ranks below $N^c$ and weak $3L$-reachability sets of at most $d$ vertices, as in \cite[Theorem~3 and Lemma~7]{BE}. Both are assumed only on networks with $N\le n^a$. Planarity is defined by excluding $K_5$ and $K_{3,3}$ as minors, which is Wagner's theorem.

\paragraph{The connection step.} The counting and the constants are checked (\texttt{size\_bound}, \texttt{ratio\_total}, \texttt{ratio\_dom}, \texttt{ratio\_rand}), and so is the step itself: \texttt{connection\_total} and \texttt{connection\_dom} give Lemma~\ref{lem:size} under Euler's bound for the cluster graph. The count there uses a spanning forest of the kept edges of cost $0$ in place of the minimum spanning tree. The cluster graph is a minor of $G$ (\texttt{clusterGraph\_isMinor}), so the bound for it follows from \texttt{EulerGirth}.

\paragraph{LOCAL.} In \texttt{CdsUniform.lean} the algorithm is fixed before the vertex set, the graph and the identifiers. For a class $P$ of connected planar networks with distinct identifiers, if one algorithm meets the guarantee of the cited theorem of~\cite{ASW} on all of $P$ in $r_0$ rounds, then one algorithm with $r_0+3L+2$ rounds meets the bounds of Theorem~\ref{thm:one}, Theorem~\ref{thm:two}, Corollary~\ref{cor:three} or Corollary~\ref{cor:four} on all of $P$, for $L\ge24/\varepsilon+1$, $28/\varepsilon+1$, $12/\varepsilon+1$ and $12/\varepsilon+1$ respectively. In Corollary~\ref{cor:three} the random bits are inputs drawn from a finite probability space for each vertex set. In Corollary~\ref{cor:four} the known bound enters through $P$, $r_0$ and the cited algorithm.

\paragraph{Broadcast CONGEST.} The equivalence of the table rule with the deletions of the connection step, the algorithm, its rounds and its message sizes are checked. The theorems \texttt{cds\_theorem5\_twelve\_log} and \texttt{cds\_theorem5\_two\_log} state that for $0<\varepsilon\le1$ and every exponent $a$ there is a constant $C$ such that for every $N$ one deterministic broadcast algorithm with messages of $\floor{\log_2N}+1$ bits computes, on every connected planar network with $n\ge2$ vertices, $N\le n^a$ and identifiers below $N$, a connected dominating set with $\abs S\le(12+\varepsilon)\,\gamma_{t,f}(G)$, respectively $\abs S\le(2+\varepsilon)\,\gamma_t(G)$, in at most $C(\floor{\log_2n}+1)$ rounds. The algorithm depends only on $N$ and the parameters. In Lean it picks the centres by a fixed choice function and not by the smallest identifier.

\paragraph{Non-vacuity.} Lemmas in the files show that the hypotheses on the cited algorithms in the main statements can be met on the network with a single edge (for Theorem~\ref{thm:five}, for particular values of $N$).

\paragraph{Not formalized.} Euler's edge bound and the results of~\cite{ASW} and~\cite{BE}, among them that $r_0$ is constant or $O(\log^*n)$ in Theorems~\ref{thm:one} and~\ref{thm:two} and Corollaries~\ref{cor:three} and~\ref{cor:four} and, for Theorem~\ref{thm:five}, the bounds on rounds, message sizes, ranks and $d$. The function $f$ of Theorem~\ref{thm:five} is a constant $C$ for each $\varepsilon$ in Lean; its form is proved in the text, and it comes from the bound $d(3L)$ of \cite[Theorem~3]{BE}, which is not explicit.

\section{Numerical checks}\label{sec:num}

The scripts build random planar graphs (Delaunay triangulations of random points, some with a fraction of the edges removed, largest component, up to $300$ vertices) with random identifiers.
\begin{itemize}
\item \path{sim/total_cds.py} takes a greedy total dominating set $T$ and runs the connection step for $L=3,4,6$ and $8$. It asserts that $K$ is connected with girth larger than $L$, that $K$ contains the minimum spanning tree of $H$, that the cost of that tree is at most $2(c-1)\le\abs T-2$, that $S$ is a connected dominating set, and that $\abs S\le(2+4/(L-1))\abs T$. The largest ratio $\abs S/\abs T$ seen is about $1.6$.
\item \path{sim/maxedge_cds.py} does the same with a greedy dominating set $D$ and identifiers as keys, and asserts $\abs S\le\abs D+2\abs{E(K)}$. On these graphs the ratio $\abs S/\abs D$ is about $2$.
\item \path{sim/congest_tables.py} takes a greedy total dominating set and builds $H'$ and the tables for an order by decreasing degree and for a random order, with $L=3,4$ and $6$ and up to $160$ vertices. It asserts that the deletion rule deletes exactly the edges of $H'$ whose ends are joined by a path of at most $L-1$ edges with smaller keys, found by search, that the kept graph is connected, has no parallel edges and has girth larger than $L$, that $S$ is a connected dominating set, and that $\abs S<(2+4/(L-1))\abs T$. The largest number of vertices $m$ in one table is $29$ for the degree order and $63$ for the random order.
\end{itemize}

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the check scripts, and to draft the text.

\end{document}